\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tikz,etoolbox}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.12in,vmargin=1.02in]{geometry}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{}
\makeatother
\usepackage{float}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The a-function and elementary star operations in spherical rank three},pdfauthor={Yifeng Zhang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\ba}{\mathbf a}
\newcommand{\U}{\mathcal U}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[The \(a\)-function and elementary stars]{The \(a\)-function and elementary star operations\\ in spherical rank three}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
Lusztig's \(a\)-function measures the degrees of the structure constants of a Hecke algebra in its canonical basis.
The largest value on a finite parabolic factor can be strictly smaller than the value on the whole word.
For nonnegative ordered weights in spherical rank at most three, one increasing elementary star on a factor of length at most sixteen suffices to recover the \(a\)-function.
We prove that sixteen is optimal and establish the sharp ratio bound \(9/8\).
\end{abstract}
\maketitle

\section{Introduction}

For a Coxeter system \((W,S)\), a \emph{factor} of \(w\) is an element
represented by a consecutive segment of some reduced expression of \(w\).
A subset of \(S\) is \emph{spherical} if the subgroup it generates is finite.
The supremum of the cardinalities of these subsets is the \emph{spherical rank}.
A weight \(L\) assigns nonnegative elements of a totally ordered abelian
group to the simple reflections, with the same value on conjugate reflections.
Write \(\ba_L(w)\) for the largest degree of a structure coefficient at
\(w\) in the Kazhdan--Lusztig basis, when this maximum exists.
Let \(m_L(w)\) be the maximum of the intrinsic \(a\)-values of the factors
of \(w\) lying in spherical standard parabolics.

Lusztig's original conjecture \cite[\S13.12(a)]{LusztigFirst} uses
the ambient \(a\)-values of these factors. Under parabolic restriction
this is the identity \(\ba_L=m_L\).
Shi disproved the identity in equal-parameter type \(\widetilde A_{10}\)
and related equality to cells \cite[Lemma~2.4 and Theorem~4.1]{ShiCounter}.
For equal parameters Belolipetsky and Gunnells ask which
groups satisfy the formula and how large the discrepancy
can be \cite[discussion after Hypothesis~2.3]{BGCells}.
Their maximum over maximal spherical factors agrees with
\(m_L\) by parabolic restriction and monotonicity under
extension of factors.
The revised conjecture \cite[\S13.12]{LusztigBook} asks whether each
two-sided cell meets a spherical parabolic. Finding a representative
there leaves open which factors account for the value on a given word.
For the complete graph case and hyperbolic systems on three generators,
factor descriptions occur in \cite{XieComplete,GaoXie}.
For affine calculations with unequal parameters see
\cite{Guilhot,GPC}. General finite-rank bounds on degrees are given in
\cite{CHbound,TangSharp}.

The moves we use originate in Kazhdan and Lusztig's string operations
\cite[\S4]{KL}. They interact with parabolic induction
\cite{GeckInd,GeckRelative} and with the unequal-parameter invariants
of Bonnaf\'e and Geck \cite{BGVogan}. Green and Xu use stars in their
study of the elements of \(a\)-value two \cite{GreenXu}.
The author's counterexamples to rank-two Vogan characterizations
\cite{ZVogan} address the determination of cells from invariants. In the regular algebra we use
the degree formula of \cite{SeriesVII} to determine precisely
when the finite parabolic maximum loses information and how a
single operation recovers it.

An increasing \emph{left elementary star} sends \(ty\) to \(sty\)
when \(st\) has order three, \(L(s)=L(t)>0\) and \(y\) is shortest in
\(\langle s,t\rangle y\). We allow both orders of \(s,t\).
Inversion gives the right operation. An induced path is the full
diagram on its vertices, with nonconsecutive vertices commuting.

\begin{theorem}[Main theorem]\label{thm:main}
Let \((W,S)\) have spherical rank at most three, with no restriction
on the cardinality of \(S\). For each \(w\in W\), the value \(\ba_L(w)\)
is the maximum of \(m_L(w)\) and all \(m_L(z)\) for which \(z\) is
obtained from a factor of \(w\) of length at most \(16\) by one increasing
left or right elementary star. The cutoff \(16\) is optimal.
One has \(8\ba_L(w)\le9m_L(w)\), with the sharp improvement
\(12\ba_L(w)\le13m_L(w)\) when there is no induced path with labels
\(4,3,4\). Equality \(\ba_L=m_L\) holds for every nonnegative weight
if and only if the endpoints of each induced path with labels \(4,3,4\)
or \(4,3,5\) are conjugate in \(W\).
For a fixed system the least cutoff valid for all weights
is \(16\) if some induced \(4,3,5\) path has nonconjugate
endpoints. Otherwise it is \(10\) if some induced \(4,3,4\)
path has nonconjugate endpoints, and zero in all other cases.
\end{theorem}

Section~\ref{sec:pre} records the parabolic results needed below.
Section~\ref{sec:witness} identifies the two factors whose ordinary maxima are too small.
Section~\ref{sec:one} deduces the single-star formula and
proves the optimal cutoffs of sixteen and ten.
Section~\ref{sec:compare} treats equality, optimal cutoffs
for a fixed system and sharp bounds at each cutoff.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Reduced words and double cosets}
Write \(\ell\) for word length, \(m_{st}\) for the order of \(st\),
\(W_I=\langle I\rangle\) and \(w_I\) for its longest element when
\(I\) is spherical. We use the subword convention for Bruhat order.
A dot indicates length-additive multiplication. Thus \(h\mid w\)
means \(w=p\cdot h\cdot q\) for some \(p,q\).
The braid theorem makes the set of letters in a reduced word,
its \emph{support}, independent of the word. Simple reflections are
conjugate exactly when joined by a sequence of odd-labelled edges.
See \cite[Chapters~1--2]{BjBr}.

A left or right descent is a generator that decreases length when
multiplied on the indicated side. In \(w=u\cdot y\), with \(u\in W_I\)
and \(y\) shortest in \(W_Iw\), both terms are unique. Call \(u\)
the \(I\)-prefix. Multiplication by \(w_I\) on the left complements
the right descent set in \(I\) for elements of \(W_I\).
A shortest representative \(d\) of \(W_I d W_I\) has no left or
right descents in \(I\), and
\[
 W_I\cap d^{-1}W_I d=W_{I\cap d^{-1} I d}.
\]
Moreover every element of \(W_I d W_I\) has a length-additive
expression \(u\cdot d\cdot v\) with \(u,v\in W_I\)
\cite[Proposition~2.7 and Corollary~2.8]{BKPST}.

\subsection{Degrees, cells and stars}
Extend \(L\) to a word by adding the weights along a reduced
expression. Over the group ring \(\Z[\Gamma]\) of the ordered
weight group, degree means the greatest exponent of \(v\) with
nonzero coefficient. The standard generators of the Hecke algebra
satisfy the braid relations and
\((T_s-v^{L(s)})(T_s+v^{-L(s)})=0\).
The product along a reduced word for \(w\) is denoted \(T_w\).
The canonical element \(C_w\) is invariant under
\(\overline{v^\gamma}=v^{-\gamma}\),
\(\overline{T_w}=T_{w^{-1}}^{-1}\) and is congruent to \(T_w\)
modulo terms of strictly negative degree in the standard basis
\cite{KL,LusztigBook,BonSemi}. For \(C_x C_y=\sum_z h_{x,y,z}C_z\), put
\[
 \ba_L(z)=\max_{x,y:\ h_{x,y,z}\ne0}\deg h_{x,y,z},\qquad
 m_L(w)=\max_{\substack{I\ {\rm spherical}\\h\in W_I,\ h\mid w}}\ba_{I,L}(h).
\]
The subscript \(I\) means calculation within \(W_I\).
A left arrow \(z\leftarrow y\) signifies that some \(C_sC_y\)
has nonzero \(C_z\)-coefficient. Use \(C_yC_s\) for right arrows.
Mutual reachability with left arrows, right arrows or both gives
left, right or two-sided cells, respectively.

In spherical rank at most three the first maximum exists and
the function restricts to the intrinsic \(a\)-function on
standard parabolics. It is nondecreasing along arrows and hence
constant on two-sided cells. These are the restriction and
monotonicity properties in \cite[Theorem~8.30 and Corollary~8.33]{SeriesVII}.
The leading terms at length-increasing simple steps give
\(\ba_L(h)\le\ba_L(w)\) whenever \(h\mid w\).
Thus \(m_L\le\ba_L\), and the anti-involution \(T_w\mapsto T_{w^{-1}}\)
gives inversion invariance of both functions. In computing \(m_L\)
one may take each factor on its support. All factors of \(w\)
belong to the parabolic on its finite support, which contains
only finitely many elements of length at most \(\ell(w)\).

For strictly positive weights the right star stays within
a right cell by \cite[arXiv~v1, Theorem~6.2(b) and Example~6.3]{BGVogan}.
The left version follows by inversion. For a failure of
the preorder statement when both star letters have weight
zero see \cite[example following Lemma~10.4]{ZOrder}.
We need the case where the two letters have positive
weight but generators outside the pair may have weight zero.

In the positive equal-parameter group of type \(A_2\),
\(C_sC_t=C_{st}\) and \(C_tC_{st}=C_{tst}+C_t\).
To lift the two arrows to \(ty,sty\), take \(K=\{s,t\}\)
and \(y\) shortest in \(W_Ky\).
Filter the Hecke algebra as a left parabolic module by
the spans of \(T_dT_u\) for \(d\in W_K\) and \(u\) shortest in
\(W_Ku\) of length at most \(j\). Modulo the span for
\(j<\ell(y)\) one has \(C_{dy}=C_dT_y\) for \(d\in W_K\).
This follows by inverting the parabolic triangular identity
\cite{GeckInd,GeckRelative}, using the argument following
\cite[equation~(2.8)]{SeriesII} for zero weights outside \(K\).
Thus both coefficients persist at the fixed suffix \(y\),
and the two words belong to a single left cell. This proves
invariance of \(\ba_L\) under each of our stars.

\subsection{Two input formulas}
Number the vertices of an induced path \(0,1,2,3\) in order, writing
digits for generators. Use the weights \((a,b,b,b)\) for edge labels
\(4,3,5\) and \((a,b,b,c)\) for \(4,3,4\). In the second case put
\(\iota(i)=3-i\). Use both orientations in this case, interchanging
\(a,c\) under \(\iota\). We mark the words
\[
 \xi=w_{\{1,2,3\}}\,12\cdot010,\qquad
 \eta=0101210323
\]
on the first and second path respectively, with entries
\(E(\xi)=a+5b\) and \(E(\eta)=2a+2b+c\).
Here \(w_{\{1,2,3\}}\,12\) is an ordinary product of length \(13\).
An inverse occurrence carries the same entry.

In spherical rank at most three,
\cite[Theorem~8.30, (7.3), (8.10) and Corollary~8.33]{SeriesVII}
gives \(\ba_L(w)\) as the maximum of \(m_L(w)\),
the intrinsic \(a\)-values of factors in the induced \(4,3,4\)
parabolics and \(E(\xi)\) for each occurrence of \(\xi\) or
\(\xi^{-1}\) as a factor. Within a \(4,3,4\) parabolic,
\cite[Theorem~5.32]{SeriesVII} gives the maximum of the spherical value and \(E(\eta)\)
for each occurrence of \(\eta\) or \(\eta^{-1}\), in either orientation.
Both formulas allow nonnegative ordered weights.

\subsection{Finite values}
Direct products add values by the tensor product formula for
canonical bases. The value at a finite longest element is its
weight \cite[\S13]{LusztigBook}. For zero parameters the same
conclusion follows from the crossed product formula
\cite[Proposition~2.10]{BonSemi}, as in
\cite[\S2.5, (2.7)]{SeriesVII}. Indeed the length of the
positive component counts the letters of positive weight
in a reduced expression \cite[Corollary~1.3]{BonDyer}.
Every reduced expression extends to one for the longest
element, whose positive component therefore has maximum
length in the positive subsystem and the same weight. In the equal positive weight \(b\) case
all elements of \(I_2(5)\) of lengths one through four have
value \(b\) \cite[\S13]{LusztigBook}.
In \(H_3\) the values are \(0,b,2b,3b,5b,6b,15b\), and only
the longest element attains \(15b\) \cite[\S8, type $H_3$]{MMMTZ}
and \cite[Example~5.1, (5.1), arXiv~v3]{RT}.
When \(b=0\) all these values vanish by group multiplication.

For the path \(4,3\) of type \(B_3\) with weights \(a,b,b\)
let \(M=\max(a,b)\). The value forms of
\cite[Lemma~5.23]{SeriesVII} consist of
\[
 0,\ a,\ b,\ a+b,\ 3b,\ 2a+2b,\ 3a+6b
\]
and
\[
 M+|a-b|,\qquad \max(6b-2a,5b-a,3a-3b),\qquad a+b+2M.
\]
On each open sector separated by \(a=b,2b\) an individual word
uses a fixed linear form, with \(3a+6b\) reserved for the longest.
In \(a>2b>0\) the coefficient of \(a\) is the number of occurrences
of \(0\). This is the rank-three coefficient in the
asymptotic formula \cite[Theorem~1.2]{GIa}, with the two
weight symbols interchanged. For the corresponding cells see
\cite{BI,BonnafeAsym}. The same coefficient can be read
off by specializing the linear form of this sector at \(b=0\).
The positive part then
belongs to \(A_1^3\), generated by the three sign changes,
and its length is the number of letters \(0\)
\cite[\S2.4]{SeriesII}. Its value is this length times \(a\)
by direct product additivity and the crossed product formula.
The values on the boundary are obtained by
specializing the adjacent linear forms, including when one weight
is zero. Indeed at any
boundary weight take a lexicographic refinement into the chosen
sector. The exact specialization theorem
\cite[Theorem~4.5]{SeriesII} projects its value back to the
primary coordinate. For either order of the infinitesimal part the hypotheses
hold by \cite[Theorem~8.30]{SeriesVII}, using the sign
isomorphism at a zero coordinate
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\section{Two witnesses across a single star}\label{sec:witness}

\begin{proposition}\label{prop:435}\label{th:path435obstruction}\label{cor:star435all}
On \(4,3,5\) write \(x=\xi\), \(x'=1x\). Then
\[
 \begin{split}
 m_L(x)&=\max(6b,2a+3b),\\
 m_L(x')&=\max(6b,2a+3b,a+5b).
 \end{split}                                                    \tag{3.1}\label{eq:ordinary435}
\]
If \(b>0\), \(x'\) is an increasing left star of \(x\), and their lengths are \(16,17\). In particular \(b<a<2b\) gives \(m_L(x)<m_L(x')\).
\end{proposition}
\begin{proof}
Write \(H=\{1,2,3\}\), \(J=\{2,3\}\), \(F=\{0,2,3\}\),
\(U=w_H\,12\), and \(v_0=23232=w_J\). The word calculation in \cite[Lemma~7.1]{SeriesVII} is
independent of its positivity assumption and gives
\[
  x=U\cdot010,\qquad x'=w_H\,2\cdot010
  =(w_H\,21v_0)\cdot(0v_0)\cdot101 .
\]
The \(\{1,2\}\)-prefixes have lengths one and two and are \(2\) and \(12\), respectively. This gives the star and exhibits the spherical factor \(w_F=0v_0\) of weight \(a+5b\) in \(x'\).
The \(H_3\) factor \(U\) has value \(6b\).
For \(b>0\) the star sends \(U\) to \(w_H2\), whose
value is \(6b\) by the coatom calculation in
\cite[\S2.3]{SeriesVII} and \cite[Example~5.1, arXiv~v3]{RT}.
Both values vanish for \(b=0\).
The only right descent of \(12\) in \(H\) is \(2\).
Multiplication on the left by \(w_H\) complements
right descents, so \(U\) has right descents \(1,3\).
They commute, and \(U\) therefore has a reduced expression
ending in \(31\). Thus \(31010=w_{\{0,1,3\}}\)
is a factor of \(x\) of weight \(2a+3b\). Both lower bounds
persist in \(x'\) since \(x\) is a suffix of \(x'\).

We next exclude \(0v_0\) from every reduced expression of \(x\).
Each braid involving \(0\) preserves the number of zeros.
Write a reduced expression as \(A_1\,0\,A_2\,0\,A_3\), with
the \(A_i\) on \(H\). The middle element lies in \(W_J1W_J\).
This holds initially in \(U\cdot010\), and braids in \(H\)
preserve it. Moving a letter of \(J\) across \(0\) changes the
middle by a factor in \(W_J\) at one end. A braid
\(0101\leftrightarrow1010\) has middle word \(1\) on both sides.
Write \(A_2=j\cdot1\cdot j'\) with \(j,j'\in W_J\) and commute
the outer parts across the adjacent zeros. We obtain
\(x=V\cdot010\cdot R\), \(V,R\in W_H\).
The word \(010\) has no descent in \(H\) on either side.
It commutes with \(1,3\), and \(2\cdot010\) cannot be written
\(010\cdot i\) with \(i\in H\), by the braid relations.
The double-coset intersection formula now gives
\[
 R\in W_{\{1,3\}},\qquad V=UR^{-1}.
\]
Indeed \((010)R(010)^{-1}=V^{-1}U\in W_H\), and every possible
\(R\) commutes with \(010\).

If \(0v_0\) uses the first zero, put \(v_0\) directly before it
by commutation. Then \(j\) must be empty, since \(v_0\) admits
no length-increasing right extension in \(W_J\). Thus \(v_0\)
is a suffix of \(V\). This requires both \(2,3\) to be right
descents of \(V=w_H(12R^{-1})\). For \(R=e,1\), the element
\(12R^{-1}\) has right descent \(2\) by the \(121=212\) braid.
For \(R=3,13\) it has right descent \(3\) since \(1,3\) commute.
Complementing descents rules out the required pair. If the
second zero is used, put \(v_0\) after it. The same argument
gives \(j'=e\), making \(v_0\) a prefix of \(R\), impossible
by support.

All proper vertex subsets are spherical. In \(H\) neither word
contains \(w_H\). Every expression for \(x\) has only fourteen
\(H\)-letters. In \(x'\) all fifteen would have to lie between the
zeros, since otherwise two consecutive zeros would remain on the
same side. The same middle-double-coset argument applies to
\(x'=w_H\,2\cdot010\), and bounds the middle length by
\(5+1+5=11\). The bound in \(H\) is therefore \(6b\).
On \(\{0,1,3\}\) the longest gives \(2a+3b\).
On \(F\) every proper element has value at most \(\max(5b,a+b)\)
by the product formula for \(A_1\times I_2(5)\), and we have
excluded the longest from \(x\).

In \(W_{\{0,1,2\}}\) any such factor has at most two zeros and
so cannot be longest. For \(0\le a\le b\) all proper values in
Section~\ref{sec:pre} are at most \(6b\).
For \(b\le a\le2b\) they are at most
\(\max(2a+2b,3a+b,5b-a)\), which is at most
\(\max(6b,2a+3b)\). In \(a\ge2b\) the slope restriction leaves
\[
 0,\ b,\ 3b,\ a,\ a+b,\ 2a-b,\ 2a+2b .
\]
These are bounded by \(2a+2b\). At a boundary we use the
specialization of the indicated sector. This proves both maxima.
The differences of \(a+5b\) from \(6b\) and \(2a+3b\) are
\(a-b\) and \(2b-a\), respectively.
\end{proof}

\begin{proposition}\label{prop:434}
On the oriented \(4,3,4\) path one has
\[
 m_L(\eta)=\max(a+2b+2c,\ a+3b,\ c+3b,\ 3a+b).                 \tag{3.2}\label{eq:ordinary434}
\]
The quantity \(E(\eta)\) exceeds this maximum exactly when \(c<a<b+c\) and \(b<a+c\).
Whenever \(b>0\), the word \(2\eta\) is an increasing left
star of \(\eta\) and has a spherical factor of value \(E(\eta)\).
\end{proposition}
\begin{proof}
Equation~\eqref{eq:ordinary434} is the ordinary affine-factor computation of \cite[proof of Theorem~5.32, equation~(5.20)]{SeriesVII}. The four differences from \(E(\eta)\) are \(a-c,\ a+c-b,\ 2a-b,\ b+c-a\). The third is the sum of the first two. All are positive precisely in the stated region, which in particular forces \(b>0\).
For the actual move, the \(\{1,2\}\)-prefix is \(1\) at \(\eta\) and \(21\) at \(2\eta\). In the factorization
\[
 2\eta=012\cdot01013\cdot232
\]
the middle factor is the longest element of \(W_{\{0,1,3\}}\), of weight \(2a+2b+c\). The two prefixes and the factorization are recorded in the
proof of \cite[Lemma~5.29]{SeriesVII}. They are identities of
Coxeter words and therefore hold at the boundary as well. Its factors have lengths \(3,5,3\), so the move takes length \(10\) to \(11\). Reversing the diagram interchanges \(a,c\).
\end{proof}

\begin{example}\label{ex:starnumbers}
In the compact \(4,3,5\) path the weights \((a,b)=(3,2)\) give \(m_L(\xi)=12\) and \(m_L(1\xi)=13\).
In the affine \(4,3,4\) path, \((a,b,c)=(2,2,1)\) gives \(m_L(\eta)=8\), whereas \(01013\mid2\eta\) has weight \(9\). The triple \((1,10,2)\) gives \(m_L(\eta)=32\), attained by the term \(c+3b\). The entry \(E(\eta)=24\) is smaller. Thus the weight determines whether the mark contributes a correction.
\end{example}

\section{The single-star formula}\label{sec:one}
For each oriented induced path mark its word \(\xi\) or \(\eta\) and its indicated value \(E\). Reverse the numbering as well on \(4,3,4\), but not on \(4,3,5\), where the labels prescribe the numbering. The inverse of a marked word carries the same value.

\begin{theorem}[The two marked factors {\cite[Theorem~1.1 and Corollary~8.33]{SeriesVII}}]\label{thm:shortlist}
At every nonnegative ordered weight in spherical rank at most three one has
\begin{equation}\label{eq:shortlist}
 \ba_L(w)=\max\bigl(\{m_L(w)\}\cup
      \{E(z): z\text{ is marked and }(z\mid w\text{ or }z^{-1}\mid w)\}\bigr).
\end{equation}
In particular, on an individual marked word \(z\) the answer is \(\max(m_L(z),E(z))\).
\end{theorem}
\begin{proof}
Substitute the affine-path formula in the factor theorem from Section~\ref{sec:pre}. Ordinary spherical contributions from an affine factor are already counted in \(m_L(w)\) since a factor of a factor is a factor. Conversely, an occurrence of an affine mark or its inverse is itself an eligible affine factor and therefore contributes. This proves the equality, including in arbitrary rank since the support of \(w\) is finite. For the last assertion observe that a mark uses its four vertices, so a second mark contained in it must have exactly the same support. On \(4,3,5\) there is only one numbering. On \(4,3,4\), the opposite mark is distinct from \(\eta\) and its inverse. Indeed \(\eta\) has three zeros and two threes, while its reflected mark has two zeros and three threes. These counts are preserved by all braid relations on this diagram. The equal lengths then exclude the other orientation as a factor.
\end{proof}

Let \(\U_L(h)\) consist of \(h\) and its images under \emph{one} increasing elementary star (left or right).
\begin{theorem}[One-star recovery]\label{th:onestar}\label{thm:one-star}
In the same setting,
\begin{equation}\label{eq:onestar}
 \ba_L(w)=\max\left(\{m_L(w)\}\cup
  \{m_L(z):h\mid w,\ \ell(h)\le16,\ z\in\U_L(h)\}\right).
\end{equation}
The uniform cutoff \(16\) is optimal.
If no induced \(4,3,5\) path satisfies \(b<a<2b\), the
optimal uniform cutoff within this class is \(10\).
\end{theorem}
\begin{proof}
If \(h\mid w\) and \(z\in\U_L(h)\), the parabolic cell and factor properties give
\[
 m_L(z)\ \le\ \ba_L(z)\ =\ \ba_L(h)\ \le\ \ba_L(w).
\]
This also applies to inverse occurrences, by right stars. Conversely if the ordinary term does not attain \(\ba_L(w)\), take a maximizing occurrence in \eqref{eq:shortlist}. For this mark \(E(z)>m_L(w)\ge m_L(z)\). Proposition~\ref{prop:435} or~\ref{prop:434} supplies a length-increasing star whose image contains the required spherical factor. The marked factor has length \(16\) or \(10\), respectively. This both gives the opposite bound and exhibits attainment, even if \(S\) is infinite.

For optimality use the isolated \(4,3,5\) diagram at \((a,b)=(3,2)\).
Now \(\ba_L(\xi)=13\) by \eqref{eq:shortlist}, but \(m_L(\xi)=12\).
A proper factor \(h\) cannot contain \(\xi\) or its inverse and there is no affine marked path. Hence \(\ba_L(h)=m_L(h)\le12\). No star on such an \(h\) can detect \(13\).

If no \(4,3,5\) path satisfies \(b<a<2b\), the same proof
reduces the cutoff to \(10\). On the isolated \(4,3,4\) path at
\((2,2,1)\), the value at \(\eta\) is \(9\), whereas a proper
factor contains no mark and has value at most \(8\).
Thus the shorter cutoff is optimal in this class.
\end{proof}

\begin{example}\label{ex:longdihedral}
The ordinary term uses spherical factors of arbitrary length. Take the dihedral system \(I_2(d)\), \(d>16\), with weight one. The longest element has \(a\)-value \(d\), and that value is detected by itself as a spherical factor. There is no \(A_2\) star, and no proper factor has that value.
\end{example}

\section{Equality and optimal distortion}\label{sec:compare}

Throughout this section \((W,S)\) has spherical rank at most
three and \(L\) is a nonnegative ordered weight. We say that
a path is in its \emph{strict range} if its marked value exceeds
the ordinary spherical maximum of the mark, as in
Propositions~\ref{prop:435} and~\ref{prop:434}.

\begin{corollary}\label{cor:unmarked}\label{cor:criterion}
For a fixed \(L\) the following conditions are equivalent.
\begin{enumerate}
\item \(\ba_L=m_L\) on all elements;
\item \(m_L\) is constant on every left cell;
\item \(m_L\) is constant on every right cell;
\item \(m_L\) is constant on every two-sided cell;
\item there is no induced \(4,3,5\) path with \(b<a<2b\), and no oriented induced \(4,3,4\) path with \(c<a<b+c,\ b<a+c\).
\end{enumerate}
Equality holds for every nonnegative ordered weight if and only if the endpoints of every such induced path are conjugate in \(W\). It suffices to test the weights that are three on one simple conjugacy class and two on all others.
\end{corollary}
\begin{proof}
If (1) holds, the three constancy statements follow from cell constancy of \(\ba_L\). If a path in (5) is present, its marked element and the explicit left-star image have different \(m_L\)-values in the same left cell. Their inverses have this property in a right cell. All four statements therefore fail. Conversely (5) makes each entry in \eqref{eq:shortlist} at most the spherical maximum of the factor on which it occurs, hence at most \(m_L(w)\).

Conjugate endpoints have equal weights. On \(4,3,5\) this forces \(a=b\). On \(4,3,4\) it forces \(a=c\). Both relations exclude the strict range. For nonconjugate endpoints give weight three to the class of the initial vertex and two elsewhere. On \(4,3,5\) the last three vertices are conjugate along the odd edges, giving \((a,b)=(3,2)\). On \(4,3,4\) one gets \((a,b,c)=(3,2,2)\) or \((3,3,2)\), according as the middle class differs from or equals the initial one in the \emph{ambient} system. Both triples are strict. These assignments are legitimate since simple conjugacy is exactly connectivity by odd edges \cite[Chapter~1]{BjBr}.
\end{proof}

\begin{example}\label{ex:oddoutside}
External odd connections matter. Start with \(4,3,5\) on \(0,1,2,3\). Add \(r\) joined to \(0,3\) by edges labelled three, and set \(m_{r1}=m_{r2}=\infty\). This is still of spherical rank three. A four-vertex subset containing \(r\) contains \(1\) or \(2\), and the original four are not spherical. The path survives as an induced subdiagram, but now all five simple generators are conjugate. The strict chamber on the isolated path is not the restriction of any global weight, and \(\ba_L=m_L\) for every weight on the enlarged diagram.
\end{example}

\begin{corollary}\label{cor:ratio3}\label{cor:distortion}
For every \(w\) one has \(8\ba_L(w)\le 9m_L(w)\).
If no orientation of any induced \(4,3,4\) path has weights in its strict range then \(12\ba_L(w)\le13m_L(w)\).
Both estimates are sharp, even for positive integral weights.
For \(m_L(w)>0\), equality in the first estimate holds precisely when
\(w\) contains a mark \(\eta\) or its inverse in an orientation
with \(a=b=2c\) and \(m_L(w)=m_L(\eta)\).
Under the additional hypothesis, equality in the second estimate
holds precisely when \(w\) contains \(\xi\) or its inverse with
\(2a=3b\) and \(m_L(w)=m_L(\xi)\).
\end{corollary}
\begin{proof}
It suffices to analyze an entry \(E=\ba_L(w)>m_L(w)\). Let \(M\) be the spherical maximum of its marked factor and put \(g=E-M\). Then \(M\le m_L(w)\).
For \(\xi\), \eqref{eq:ordinary435} gives \(g=\min(a-b,2b-a)\).
Adding these two differences gives \(2g\le b\), and \(12g\le6b\le M\). Thus \(12E\le13M\), with \(E=13\), \(M=12\) at \((a,b)=(3,2)\).
For \(\eta\), \eqref{eq:ordinary434} and \(a>c\) give
\[
  g=\min(a-c,a+c-b,b+c-a).
\]
The first and third terms give \(2g\le b\). The first and second give \(2g\le2a-b\). Using \(M\ge a+3b\) yields
\[
    2M\ge2a+6b\ge7b+2g\ge16g.
\]
Consequently \(8E\le9M\), with equality \(M=8,\ E=9\) at \((a,b,c)=(2,2,1)\). The inequalities make
sense in any ordered abelian group.

In either equality case with \(m_L(w)>0\), the attaining mark must
satisfy \(M=m_L(w)\). The stronger estimate for \(\xi\) excludes
that mark from equality in the first bound. For \(\eta\), equality
forces \(b=2g\), \(2a-b=2g\) and \(a-c=g\), so \(a=b=2c\).
For \(\xi\), equality in \(2g\le b\) forces \(a-b=2b-a\).
Conversely these weight relations give the stated equalities by
substitution whenever \(M=m_L(w)\).
\end{proof}

\begin{example}\label{ex:starcurves}
For real weights let \(t=a/b\) with \(b>0\). On \(4,3,5\) the two graphs are
\[
 m_L(\xi)/b=\max(6,2t+3),\qquad
 \ba_L(\xi)/b=\max(6,2t+3,t+5).
\]
The first has a corner at \(3/2\). The second is linear between \(1\) and \(2\). On \(4,3,4\) put \(u=c/b\). The strict range is
\(0<t-u<1,\ t+u>1\), and the opposite orientation interchanges \(t,u\).
At \(a=c=b\), both functions give \(5b\) on \(\eta\). Replacing \(a\) by \(b+\varepsilon\) for \(0<2\varepsilon<b\) gives \(5b+\varepsilon\) for \(m_L(\eta)\) and \(5b+2\varepsilon\) for \(\ba_L(\eta)\). Figure~\ref{fig:marks} shows why this discrepancy disappears on the diagonal.
\end{example}
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=2.25cm,y=1.35cm,>=Stealth,font=\small]
 \fill[blue!13] (1,6)--(2,7)--(1.5,6)--cycle;
 \draw[gray!65,densely dotted] (1,5.55)--(1,6)
     (1.5,5.55)--(1.5,6.5) (2,5.55)--(2,7)
     (0,7)--(2,7);
 \draw[->] (0,5.55)--(2.78,5.55) node[right] {$t$};
 \draw[->] (0,5.55)--(0,8.65);
 \foreach \x/\lab in {1/1,1.5/{3/2},2/2}
     \draw (\x,5.55)--++(0,-.05) node[below] {$\lab$};
 \foreach \y in {6,7,8}
     \draw (0,\y)--++(-.03,0) node[left] {$\y$};
 \draw[very thick] (0,6)--(1,6)--(2,7)--(2.65,8.3);
 \draw[thick,blue!65!black,dashed] (1,6)--(1.5,6)--(2,7);
 \fill (1,6) circle(1.4pt) (2,7) circle(1.4pt);
 \fill[blue!65!black] (1.5,6) circle(1.4pt);
 \node[anchor=west] at (.16,8.3) {$4,3,5$};
 \node[anchor=east] at (1.65,7.36) {$\ba_L(\xi)/b$};
 \draw[->] (1.35,7.12)--(1.43,6.47);
 \node[blue!65!black,anchor=east] at (2.75,6.15) {$m_L(\xi)/b$};
 \draw[->,blue!65!black] (2.07,6.17)--(1.66,6.28);
\end{tikzpicture}
\hspace{.36cm}
\begin{tikzpicture}[x=1.94cm,y=1.94cm,>=Stealth,font=\small]
 \fill[blue!15] (.5,.5)--(1,0)--(2,1)--(2,2)--cycle;
 \fill[black!9] (.5,.5)--(0,1)--(1,2)--(2,2)--cycle;
 \draw[gray!65,densely dotted] (0,.5)--(1,.5)--(1,0)
     (.5,0)--(.5,1)--(0,1) (2,0)--(2,2)--(0,2);
 \draw[->] (0,0)--(2.32,0) node[right] {$t$};
 \draw[->] (0,0)--(0,2.32) node[above] {$u$};
 \foreach \x in {1,2}{
     \draw (\x,0)--++(0,-.035) node[below] {$\x$};
     \draw (0,\x)--++(-.035,0) node[left] {$\x$};}
 \draw (0,1)--(1,0)--(2,1) (0,1)--(1,2);
 \draw[thick] (0,0)--(2,2);
 \fill[blue!65!black] (1,.5) circle(1.7pt);
 \fill (.5,1) circle(1.7pt);
 \node[blue!65!black] at (1.52,1.02) {$\eta$};
 \node at (.91,1.47) {$\iota(\eta)$};
 \node[anchor=west] at (.15,2.19) {$4,3,4$};
\end{tikzpicture}
\caption{The two corrections. On the left the dashed
segments show the spherical maximum where it differs
from the value. On the right the shaded regions extend
parallel to the diagonal beyond the displayed square.
The corner at $t=3/2$ on the left yields $13/12$.
The two interior dots on the right yield $9/8$, one for each orientation.}
\label{fig:marks}
\end{figure}

\begin{corollary}[Optimal cutoffs and bounds for a fixed system]\label{cor:starprofile}
Let \(r\ge0\) be an integer and let \(M_r(w)\) denote the right
side of \eqref{eq:onestar} with \(16\) replaced by \(r\). In
particular \(M_0=m_L\). Let \(\mathcal Z_L\) consist of the
marked words and their inverses with \(E(z)>m_L(z)\).
Then \(M_r(w)\) is attained, and
\[
 M_r(w)=\max\bigl(\{m_L(w)\}\cup
    \{E(z):z\in\mathcal Z_L,\ z\mid w,\ \ell(z)\le r\}\bigr).
\]
Let \(p,q\) be positive integers with \(p\le q\), and let
\(d\in\Gamma\) be nonnegative. Then
\[
 \begin{gathered}
 p\ba_L(w)\le qM_r(w)+d \qquad(w\in W)\\
 \Longleftrightarrow\qquad
 pE(z)\le q m_L(z)+d \qquad(z\in\mathcal Z_L,\ \ell(z)>r).
 \end{gathered}
\]
The least cutoff giving equality \(M_r=\ba_L\) is the largest
length in \(\mathcal Z_L\), taken to be zero for the empty set.

Write \(\mathsf A\) and \(\mathsf C\) for the existence of an
induced \(4,3,4\) and \(4,3,5\) path, respectively, with
nonconjugate endpoints in \(W\). Over all nonnegative ordered
weights on this system the least cutoff is \(16\) if \(\mathsf C\)
holds, \(10\) if only \(\mathsf A\) holds, and zero otherwise.
For each \(r\), the least rational \(q/p\ge1\) giving the bound
above with \(d=0\) for all these weights is
\[
 R_r=\max\bigl(\{1\}\cup\{9/8:\mathsf A,\ r<10\}
                       \cup\{13/12:\mathsf C,\ r<16\}\bigr).
\]
If \(S\ne\varnothing\), this bound is attained at a positive
integral weight with \(M_r(w)>0\).
\end{corollary}

\begin{proof}
Every candidate from \(h\mid w\) is bounded by \(\ba_L(h)\),
even if the star introduces a letter outside the support of
\(w\). By \eqref{eq:shortlist} this is bounded by the displayed
maximum when \(\ell(h)\le r\). Conversely, every indicated
entry is exposed by a star on that mark, by
Propositions~\ref{prop:435} and~\ref{prop:434} and inversion.
The support of \(w\) is finite and contains the support of
every factor. Hence \(w\) has only finitely many factors,
even if infinitely many stars are available. This proves the formula and attainment.

A proper factor of a marked word cannot contain a mark. Indeed a contained
mark must use the same four vertices, whose edge labels determine
its length. A mark of the same length is the word itself,
and the strict orientation on \(4,3,4\) is determined by
the heavier endpoint. Thus \(M_r(z)=m_L(z)\) and \(\ba_L(z)=E(z)\)
for every \(z\in\mathcal Z_L\) longer than \(r\).
This proves necessity. Conversely, if \(\ba_L(w)>M_r(w)\),
an attaining mark \(z\mid w\) in \eqref{eq:shortlist} has length
greater than \(r\) and \(m_L(z)\le M_r(w)\). The asserted
bound follows. Take \(p=q=1\) and \(d=0\) for the least cutoff.

A strict mark requires nonconjugate endpoints by
Corollary~\ref{cor:criterion}. The two estimates on individual
marks in the proof of Corollary~\ref{cor:distortion} now give
the upper bound \(R_r\). On a path witnessing \(\mathsf A\),
orient it so the last vertex is outside the common conjugacy
class of the two middle vertices. At least one endpoint has
this property. Give its class weight one and every other
class weight two. Then \((a,b,c)=(2,2,1)\), so the mark gives
\(9/8\) for \(r<10\). On a path witnessing \(\mathsf C\),
give the initial class weight three and every other class
weight two. This gives \((a,b)=(3,2)\) and \(13/12\) for
\(r<16\). In either case the same mark forces the corresponding
cutoff. For \(R_r=1\) and \(S\ne\varnothing\), take a simple reflection
at equal weight one.
\end{proof}

\begin{example}\label{ex:starsupremum}
For a fixed nonzero nonnegative real weight the supremum of
\(\ba_L(w)/M_r(w)\) over \(M_r(w)>0\) is
\[
 \sup\bigl(\{1\}\cup\{E(z)/m_L(z):
                     z\in\mathcal Z_L,\ \ell(z)>r\}\bigr).
\]
Indeed the same comparison bounds every ratio by one of
the displayed numbers, and each number occurs. In infinite
rank the supremum need not be a maximum. Take countably
many \(4,3,5\) paths with all exponents between different
paths infinite. On path \(n\ge1\) put \(b=1\) and
\(a=3/2-1/(n+2)\). For \(r<16\) the marked ratios
\((5+a)/6\) increase to \(13/12\) without attaining it.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:one-star} proves recovery and optimality.
Corollary~\ref{cor:criterion} gives the diagram condition.
Corollary~\ref{cor:distortion} supplies the two bounds,
and Corollary~\ref{cor:starprofile} determines the least
cutoff for each diagram.
\end{proof}

\end{document}